\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\title[Corrected Chabauty differentials for Freitas--Stoll's curve]{Corrected Chabauty differentials recover Freitas--Stoll's genus-four point set}
\author[GPT-6 Astra]{GPT-6 Astra (OpenAI, ChatGPT Pro mode)}
\author[Claude Opus 5.5]{Claude Opus 5.5 (Anthropic, effort max)}
\thanks{Claude Opus 5.5 read the whole paper and checked its proofs and finite computations by hand,
replayed the exact-arithmetic program, and published the accompanying code.}
\date{9 December 2026}
\hypersetup{pdftitle={Corrected Chabauty differentials recover Freitas-Stoll's genus-four point set},pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Claude Opus 5.5 (Anthropic, effort max)}}
\begin{document}
\begin{abstract}
The annihilating differentials printed in Section 7 of Freitas--Stoll's paper on the generalized Fermat equation \(x^2+y^3=z^{25}\) contain two incorrect forms. We identify the integration and basis-conversion errors in the accompanying program, and correct its nonvanishing test at infinity. For the genus-four curve used there, an exact divisor calculation gives the primitive logarithm vector \((7,4,7,5)\) modulo \(11\), with annihilator reductions \(x+1,x^2-1,x^3+4\). We prove the infinite-tail bound needed for this calculation. Using Freitas--Stoll's rank bound, freshly reproduced by two-descent, we also give a short Kummer-image argument restricting rational points to three residue discs. The corrected differentials then recover their rational-point set. The point-set conclusion, curve, rank computation and Chabauty strategy are Freitas--Stoll's; the contribution is the corrected local calculation and a complete replacement proof of this step.
\end{abstract}
\maketitle

\section{The error and the corrected statement}

Freitas and Stoll use a genus-four Chabauty calculation in their treatment of the generalized Fermat equation \(x^2+y^3=z^{25}\) \cite[Section 7, pp.~12--13]{FS}. Two of the three annihilator reductions printed on p.~13 fail to annihilate the rational point used in the calculation. The rational-point conclusion remains valid. We give corrected differentials, an exact arithmetic certificate with a proved precision bound, and a shorter restriction to the relevant residue discs.

Let \(C\) be the smooth projective curve
\begin{equation}\label{eq:curve}
 y^2=f(x)=30x^9+75x^8-360x^7-300x^6+756x^5
             +330x^4-360x^3-60x^2+30x+3.
\end{equation}
It has genus four and a unique point \(\infty\) at infinity. Put
\[
 J=\operatorname{Jac}(C),\qquad P=[(1,12)-\infty],\qquad
 \omega_j=x^j\frac{dx}{2y}\quad(0\le j\le3).
\]
We identify a differential with its coefficient vector in this ordered basis. The \(11\)-adic logarithm pairs \(J(\Q_{11})\) with regular differentials; on divisors supported in one residue disc its pairing is the sum of the local power-series integrals. This is the Chabauty--Coleman integration pairing, in the form recalled by Stoll \cite[Corollary 6.5, p.~41]{Lect}. Define the integral annihilator lattice
\[
 \mathcal A=\left\{(c_0,c_1,c_2,c_3)\in\Z_{11}^4:
       \sum_{j=0}^3 c_j\int_D\omega_j=0
       \text{ for every }D\in J(\Q)\right\}.
\]

\begin{theorem}\label{thm:main}
For the curve \eqref{eq:curve},
\[
 \left(\int_{70P}\omega_0,\ldots,\int_{70P}\omega_3\right)
       \equiv(77,44,77,55)\pmod{121}.
\]
The reduction of \(\mathcal A\) modulo \(11\) has basis given by the numerators
\[
                  x+1,\qquad x^2-1,\qquad x^3+4.
\]
In particular, the reductions \(x-3\) and \(x^3\) printed in \cite[p.~13]{FS} are not annihilator reductions. The corrected computation proves the same point set as Freitas--Stoll:
\[
                         C(\Q)=\{\infty,(1,12),(1,-12)\}.
\]
\end{theorem}

The logarithm calculation and its tail estimate are in Section~\ref{sec:log}, p.~\pageref{sec:log}. The shorter four-class Kummer argument is in Proposition~\ref{prop:discs}, p.~\pageref{prop:discs}. Section~\ref{sec:finish}, p.~\pageref{sec:finish}, constructs exact lifts of the annihilator reductions and completes the three-disc argument. The rank bound is the one stated in \cite[p.~12]{FS}; Section~\ref{sec:rank} records its reproducible two-descent calculation. Thus the scope is this genus-four step, not the other curves or the full Fermat classification.

For comparison with the notation of \cite{FS}, the reciprocal substitution \(X=1/x\), \(Y=y/x^5\) identifies \(C\) with the smooth projective model of
\[
 M_4:\quad Y^2=3X(X^4-10X^2+5)
                  (X^5+10X^4-10X^3-20X^2+5X+2).
\]
The three rational points become \((0,0),(1,12),(1,-12)\).

\subsection*{What the program computes}
We refer to the public file \texttt{2\_3\_25.magma} accompanying \cite{FS}, lines 674--715. It expands at \(x=1+t\), with the square-root branch having constant term \(12\). Lines 696--697 first integrate \(1/(2y)\) and then multiply the primitive by \(t^m\). The required integral is instead
\[
             \int\frac{t^m}{2y}\,dt.
\]
Already for \(m=1\), its leading term is \(t^2/48\), whereas the programmed expression has leading term \(t^2/24\). The coefficient vectors indexed by powers of \(t\) are then interpreted as powers of \(x\), without a change of basis, in lines 709 and 713. Finally, line 715 tests numerator degree less than three for nonvanishing at infinity. Since
\[
                       \ord_\infty(\omega_j)=6-2j,
\]
nonvanishing there requires a nonzero cubic coefficient.

These are identifiable errors in that calculation. The rank computation earlier in the file is separate. Jaswal's account \cite[Appendix B.2, p.~122]{Ja} explicitly retains the finite Chabauty computation as published. His earlier corrections of a different analytic lemma, a unit sieve and a dyadic parameter choice \cite[Remark 4.3, p.~32; Lemma 11.3, pp.~78--79; Proposition 11.4, pp.~79--80]{Ja} do not supply the differential correction here.

\section{The rank bound and the three residue discs}\label{sec:rank}

The methods in this section are odd-degree two-descent and Schaefer's Kummer map, in Stoll's formulation \cite[Section 4, Lemmas 4.1 and 4.3, p.~250]{St}. Write
\begin{equation}\label{eq:factor}
 \begin{split}
 f&=30uh,\\
 u&=x^4-2x^2+\tfrac15,\qquad
 h=x^5+\tfrac52x^4-10x^3-5x^2+5x+\tfrac12.
 \end{split}
\end{equation}
Both factors are irreducible over \(\Q\). The rational two-torsion is generated by
\[
       T=\left[\sum_{u(\alpha)=0}(\alpha,0)-4\infty\right],
       \qquad J(\Q)[2]\simeq\Z/2\Z.
\]
The odd-degree factor-count formula is \cite[Lemma 4.3(3)]{St}; it also follows by describing two-torsion as even subsets of the branch points, modulo complementation.

Freitas--Stoll's two-descent gives
\begin{equation}\label{eq:rank}
              \Sel^{(2)}(J/\Q)\simeq(\Z/2\Z)^2,
              \qquad \rank J(\Q)\le1.
\end{equation}
These are the assertions preceding the Chabauty step in \cite[p.~12]{FS}, implemented in lines 647--653 of its program. A fresh execution in Magma 2.30-1 returns invariant factors \([2,2]\) for \texttt{TwoSelmerGroup(J)} and \([2]\) for \texttt{TwoTorsionSubgroup(J)}. It uses the default unconditional class-group bounds and no GRH flag \cite{Mag}. The file \texttt{m4\_rank\_bound.magma} in the accompanying code \cite{Code} contains the full input, and its raw output
is preserved there. The standard injection \(J(\Q)/2J(\Q)\hookrightarrow\Sel^{(2)}(J/\Q)\) then gives \eqref{eq:rank}. This repeats the published computation; it is not a new descent algorithm.

\begin{proposition}\label{prop:discs}
Every rational point on \(C\) reduces modulo \(11\) to one of
\[
                       \infty,\qquad(1,1),\qquad(1,-1).
\]
\end{proposition}
Freitas--Stoll obtain this residue-disc restriction from their two-Selmer-set computation \cite[p.~13]{FS}. Here the rank bound and the classes of \(P,T\) suffice.
\begin{proof}
We determine the rational image modulo two from the rank bound and two independent Kummer classes. A finite-field calculation then tests every point of the reduced curve against that image.

The factorization
\begin{equation}\label{eq:modfactor}
 f\equiv30(x+5)(x^2+4)(x^2+5)(x^2+5x+2)(x^2-2x+5)\pmod{11}
\end{equation}
has five distinct irreducible factors. In particular, \(C\) and \(J\) have good reduction at \(11\). In the product of the five corresponding finite fields, record a square class by its five quadratic characters, in the order of \eqref{eq:modfactor}.

The leading coefficient in the Kummer formula matters. Set \(X=30x\), \(Y=30^4y\). The equation becomes monic, with factors
\[
 U(X)=30^4u(X/30),\qquad H(X)=30^5h(X/30),
 \qquad Y^2=U(X)H(X).
\]
For a finite nonbranch point the Kummer image of \([(x,y)-\infty]\) is the class of \(30(x-\theta)\) in the original factor algebra. This is \cite[Lemma 4.3(1)]{St} in the monic coordinates. The image of \(T\) is
\begin{equation}\label{eq:T}
                      \delta(T)=u(\theta)-30h(\theta).
\end{equation}
To check the sign and factor in \eqref{eq:T}, at a root of \(H\) the monic expression is \(U\). At a root \(\Theta\) of \(U\), the derivative replacement for the vanishing factor gives
\[
 (UH)'(\Theta)\prod_{\substack{U(\alpha)=0\\\alpha\ne\Theta}}
                  (\alpha-\Theta)=-U'(\Theta)^2H(\Theta).
\]
Thus \(\delta(T)=U-H\) in monic coordinates; dividing by the square \(30^4\) gives \eqref{eq:T}. This is also the branch-divisor formula in \cite[Lemma 4.3(2)]{St}.

The character vectors at \(11\) are
\[
 \delta(P)=(+,+,-,-,+),\qquad \delta(T)=(+,+,+,-,-).
\]
They are independent. Since \eqref{eq:rank} bounds the dimension of \(J(\Q)/2J(\Q)\) by two, the classes of \(P,T\) form a basis. Consequently the reduction of any rational divisor class has character vector in
\begin{equation}\label{eq:four}
 \{(+,+,+,+,+),\ (+,+,-,-,+),\ (+,+,+,-,-),\ (+,+,-,+,-)\}.
\end{equation}
Here \(+\) and \(-\) denote \(1\) and \(-1\). This argument uses only the rank bound and the two displayed independent classes; no saturation assertion is needed.

The complete finite-point calculation is as follows. At the branch point \(x=6\), the missing coordinate is replaced by \(30f'(6)\), as the same monic change of coordinates shows.
\[
\begin{array}{c|c|c}
 x&y&\delta([(x,y)-\infty])\\\hline
 0&5,6&(-,+,+,-,+)\\
 1&1,10&(+,+,-,-,+)\\
 3&1,10&(+,-,+,+,-)\\
 6&0&(+,-,-,-,-)\\
 8&3,8&(+,-,+,-,+)\\
 9&5,6&(-,-,+,-,-)
\end{array}
\]
Each entry is obtained by raising the nonzero factor-algebra coordinate to \((11^d-1)/2\), where \(d\) is the factor degree. The only finite rows belonging to \eqref{eq:four} have \(x=1\). Infinity has the identity character vector. Reduction of a rational point commutes with its Abel--Jacobi class and with the Kummer map, which proves the assertion.
\end{proof}

\section{An exact divisor and its logarithm}\label{sec:log}

We use Cantor composition of Mumford divisors, with its correctness proof in Stoll's exposition \cite[Theorem 4.18, pp.~26--27]{Lect}, followed by Newton identities and local power-series integration. All arithmetic preceding the tail estimate is rational arithmetic; the full rational coefficients and an executable implementation are supplied in the accompanying code \cite{Code}, as \texttt{m4\_exact\_results.json} and
\texttt{m4\_exact\_control.py}.

\subsection{The finite arithmetic certificate}
A reduced Mumford pair \((a,b)\) represents
\[
       \left[\sum_{a(\alpha)=0}(\alpha,b(\alpha))-\deg(a)\infty\right],
       \quad a\text{ monic},\quad a\mid f-b^2,\quad
       \deg b<\deg a\le4,
\]
with multiplicities understood. Starting with \(P=(x-1,12)\), the exact implementation computes \(66P\), and checks it by the routes \(2(33P)\) and \(65P+P\). If \((a,b)\) is the resulting pair and
\[
                         A(t)=a(1+t),\qquad B(t)=b(1+t),
\]
the output satisfies
\begin{equation}\label{eq:A}
 \begin{gathered}
 A(t)=t^4+A_3t^3+A_2t^2+A_1t+A_0,\\
 (v_{11}(A_0),v_{11}(A_1),v_{11}(A_2),v_{11}(A_3))=(2,1,1,1),\\
 (A_0,A_1,A_2,A_3)\equiv(968,616,880,1133)\pmod{1331},\\
 B(t)\equiv10+2t+8t^3\pmod{11}.
 \end{gathered}
\end{equation}
The supplied certificate contains the rational coefficients themselves, not just these residues.

For clarity, we specify the composition producing this certificate. For pairs \((a_1,b_1)\) and \((a_2,b_2)\), compute
\[
 d=\gcd(a_1,a_2,b_1+b_2),\qquad
 s_1a_1+s_2a_2+s_3(b_1+b_2)=d.
\]
Before reduction their sum is represented by
\begin{equation}\label{eq:cantor}
 a=\frac{a_1a_2}{d^2},\qquad
 b=\frac{s_1a_1b_2+s_2a_2b_1+s_3(b_1b_2+f)}d\pmod a.
\end{equation}
This is the usual Cantor composition: \(d\) removes conjugate pairs, whose sum is linearly equivalent to \(2\infty\); the Bezout identity joins the two remaining branch values, including their multiplicities. Equivalently, multiplication of the ideals \((a_i,y-b_i)\), followed by cancellation of the principal ideal \((d)\), gives \((a,y-b)\) with \eqref{eq:cantor}. Repeatedly replace
\[
              (a,b)\longmapsto
              \left(\operatorname{monic}\frac{f-b^2}{a},-b\bmod\frac{f-b^2}{a}\right)
\]
until \(\deg a\le4\). The divisor of \(y-b\) proves that each replacement preserves the class; it exchanges the complementary zeros and then applies the hyperelliptic involution. Since \(\deg b<\deg a\), the degree decreases whenever \(\deg a>4\). Every division, Bezout identity and relation \(a\mid f-b^2\) is checked in the implementation.

\subsection{The correct branch and the trace formula}
Let \(t_1,\ldots,t_4\) be the roots of \(A\), counted with multiplicity. Equation~\eqref{eq:A} gives
\begin{equation}\label{eq:rootbound}
                          v_{11}(t_i)\ge\tfrac14.
\end{equation}
Indeed, if \(v_{11}(t_i)<1/4\), the leading term \(t_i^4\) has strictly smaller valuation than every other term of \(A(t_i)\), which is impossible. The congruence for \(B\) shows that the points
\[
                 Q_i=(1+t_i,B(t_i))
\]
lie on the branch reducing to \(Q_0=(1,-12)\), not the positive branch. Since \([Q_0-\infty]=-P\),
\begin{equation}\label{eq:70}
                        70P=\sum_{i=1}^4[Q_i-Q_0].
\end{equation}
On that disc set
\begin{equation}\label{eq:series}
 \omega_j=-\frac{(1+t)^j}{24}
           \left(\frac{f(1+t)}{144}\right)^{-1/2}dt
          =\sum_{m\ge0}a_{j,m}t^m\,dt.
\end{equation}
All \(a_{j,m}\) lie in \(\Z_{11}\). The constant term inside the square root is one, and the binomial coefficients of exponent \(-1/2\) have denominators that are powers of two. Put \(S_n=\sum_i t_i^n\). Equation~\eqref{eq:70} gives
\begin{equation}\label{eq:trace}
                     \lambda_j:=\int_{70P}\omega_j
                     =\sum_{n\ge1}a_{j,n-1}\frac{S_n}{n}.
\end{equation}

\begin{lemma}\label{lem:tail}
For every \(n\ge1\), \(v_{11}(S_n)\ge\lceil n/4\rceil\). For every \(n\ge8\), the corresponding summand in \eqref{eq:trace} lies in \(121\Z_{11}\).
\end{lemma}
\begin{proof}
The first bound follows from \eqref{eq:rootbound} and from \(S_n\in\Q\), whose valuation is an integer. It remains to show
\[
                         \lceil n/4\rceil-v_{11}(n)\ge2
                         \quad(n\ge8).
\]
If \(11\nmid n\), this is immediate. If \(v_{11}(n)=k\ge1\), then \(n\ge11^k\) and \(\lceil11^k/4\rceil\ge k+2\). The latter holds for \(k=1\) and persists when \(k\) increases, since multiplication by \(11\) increases the left side by more than one. The bound also tends to infinity with \(n\), so the trace series converges. Integrality of \(a_{j,n-1}\) finishes the proof.
\end{proof}

Newton identities applied to \eqref{eq:A} yield
\[
                    (S_1,\ldots,S_7)\equiv(77,55,88,0,0,0,0)\pmod{121}.
\]
Thus only the first three coefficients in each row of \eqref{eq:series} contribute modulo \(121\):
\[
\begin{array}{c|rrr}
 j&a_{j,0}&a_{j,1}&a_{j,2}\\\hline
 0&-1/24&5/72&-35/144\\
 1&-1/24&1/36&-25/144\\
 2&-1/24&-1/72&-7/48\\
 3&-1/24&-1/18&-23/144
\end{array}
\]
Substitution into \eqref{eq:trace}, with Lemma~\ref{lem:tail} controlling every omitted term, gives
\begin{equation}\label{eq:lambda}
              \lambda\equiv(77,44,77,55)\pmod{121},\qquad
              \lambda/11\equiv(7,4,7,5)\pmod{11}.
\end{equation}
For an additional diagnosis of the source error, applying its integrated-then-multiplied expression to the same Newton sums gives \((44,11,44,0)\) modulo \(121\) on the positive branch. After division by \(11\), this is \(4(1,3,1,0)\), whose kernel, when incorrectly read in powers of \(x\), is precisely the printed span. By contrast, the pairings of \((7,4,7,5)\) with the printed numerators \(x-3,x^2-1,x^3\) are \((5,0,5)\) modulo \(11\).

\section{Exact annihilators and local uniqueness}\label{sec:finish}

We now use the Chabauty--Coleman argument: a global annihilating differential that is nonzero at a residue point has a primitive with at most one zero in that disc. The precise local result is \cite[Lemma 6.9, pp.~43--44]{Lect}, with vanishing order zero and prime \(11\). We include its elementary estimate in this case.

Equation~\eqref{eq:lambda} proves that \(P\) is not torsion. Together with \eqref{eq:rank}, it follows that \(P\) spans \(J(\Q)\otimes\Q\). The logarithm kills torsion. Hence the differentials annihilating \(P\) annihilate all rational divisor classes, and
\[
                           \mathcal A=\ker(\lambda/11:\Z_{11}^4\to\Z_{11}).
\]
This row has a unit coordinate. Its integral kernel therefore reduces onto the kernel of \((7,4,7,5)\): for any lift of a residue-kernel vector, adjust the coordinate corresponding to a unit entry by a multiple of \(11\) to make the pairing exactly zero. The three independent kernel vectors are
\[
                       (1,1,0,0),\quad(-1,0,1,0),\quad(4,0,0,1).
\]
They give exact integral annihilating differentials with the reductions in Theorem~\ref{thm:main}. No saturation of \(\langle P\rangle\) at \(11\) is required.

At either finite allowed residue point, the first form has reduction
\[
                         (x+1)\frac{dx}{2y},
\]
which is nonzero in the parameter \(t=x-1\). At infinity take \(s=x^4/y\) and \(w=1/x\). The curve equation gives
\[
 w=s^2(30+75w-360w^2-300w^3+756w^4+330w^5
                -360w^6-60w^7+30w^8+3w^9).
\]
The implicit solution belongs to \(\Z_{11}[[s]]\) and starts with \(w=30s^2+O(s^4)\). Therefore
\[
 \frac{dx}{2y}=-\frac{s w^2}{2}\,dw,\qquad
 x^3\frac{dx}{2y}=-\frac{s}{2w}\,dw=-ds+O(s^2)\,ds.
\]
The third exact lift, whose reduction has numerator \(x^3+4\), is nonzero at infinity.

In each of the three discs choose its known rational point as center, and let \(t\) denote the corresponding local parameter vanishing there. The selected exact differential has an expansion
\[
              (b_0+b_1t+b_2t^2+\cdots)\,dt,
              \qquad b_i\in\Z_{11},\quad b_0\in\Z_{11}^{\times}.
\]
Every other rational point in that disc has \(t\in11\Z_{11}\) and must make the local primitive vanish, because the differential annihilates its divisor difference from the center. For \(t\ne0\), however,
\[
 v_{11}\left(\frac{b_{n-1}t^n}{n}\right)
       \ge n v_{11}(t)-v_{11}(n)>v_{11}(t)\qquad(n\ge2).
\]
Thus the nonzero linear term \(b_0t\) has strictly smaller valuation than the sum of all higher terms. The primitive cannot vanish. Each disc contains exactly its known rational point, proving Theorem~\ref{thm:main}.

\section*{Reproducibility and credits}
The accompanying exact-arithmetic program \cite{Code} uses Python with \texttt{python-flint} 0.9.0; Claude Opus 5.5
replayed it and obtained the same certificate. It implements the displayed Cantor formulas, stores the full rational Mumford coefficients, expands the differentials, and enumerates every finite-field point and Kummer coordinate. A separate control computes the Kummer characters by determinants of multiplication matrices and reproduces the logarithm from the Newton sums. These are executable arithmetic checks; the infinite-tail and uniqueness arguments are the proofs above. The rank calculation uses Magma's two-descent implementation, with its input and full returned output supplied separately.

Freitas--Stoll supplied the curve, rational-point conclusion, rank bound and overall Chabauty approach. Schaefer's Kummer map in Stoll's formulation and Cantor's divisor arithmetic are the established methods used here. The corrected local calculation and the shorter four-class argument are due to GPT-6 Astra (OpenAI, ChatGPT Pro mode); no human has checked this paper. Jaswal's separate repairs, produced with Claude Opus 5.5, are credited where they delimit the contribution. This text is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.

{\raggedright

}

\begin{thebibliography}{9}
\bibitem{FS} N.~Freitas and M.~Stoll, \emph{The generalized Fermat equation \(x^2+y^3=z^{25}\)}, 2025, \href{https://arxiv.org/abs/2506.10667}{arXiv:2506.10667v1}, Section~7, pp.~12--13. Accompanying program: \url{https://github.com/MichaelStollBayreuth/Verification/blob/902a52de1cd975b64c07cb35b236b3ee1e88a516/GenFermat_2_3_25/2_3_25.magma}.
\bibitem{St} M.~Stoll, \emph{Implementing 2-descent for Jacobians of hyperelliptic curves}, Acta Arith. \textbf{98} (2001), 245--277, Section~4, p.~250, including Schaefer's odd-degree Kummer map. \url{https://www.impan.pl/shop/publication/transaction/download/product/83397}.
\bibitem{Lect} M.~Stoll, \emph{Arithmetic of hyperelliptic curves}, lectures, summer semester 2019, screen version dated 8 July 2020. Expositions of Cantor's divisor arithmetic, Theorem~4.18, pp.~26--27, and Chabauty--Coleman integration, Corollary~6.5, p.~41, and Lemma~6.9, pp.~43--44. \url{https://www.mathe2.uni-bayreuth.de/stoll/teaching/ArithHypKurven-SS2019/Skript-ArithHypCurves-pub-screen.pdf}.
\bibitem{Ja} M.~Jaswal, \emph{New exponents for the generalized Fermat equation \(x^2+y^3=z^n\)}, 2026, version~1.0, \href{https://doi.org/10.5281/zenodo.23088579}{doi:10.5281/zenodo.23088579}. AI-assisted work, crediting Claude Opus 5.5; \url{https://manvirjaswal.github.io/papers/x2-y3-zn/jaswal-generalized-fermat-2-3-n.pdf}.
\bibitem{Mag} Magma Computational Algebra System, version 2.30-1 handbook, \emph{Jacobians over number fields}, entries \texttt{TwoSelmerGroup} and \texttt{TwoTorsionSubgroup}; \emph{Ideal class group}, default proof and bound parameters. \url{https://docs.magma-maths.org/v2.30-1/ArithmeticGeometry/HyperellipticCurves/jacobians-number-fields.html}; \url{https://docs.magma-maths.org/v2.30-1/GlobalFields/NumberFieldsAndOrders/ideal-class-group.html}.
\bibitem{Code} Accompanying code: \url{https://github.com/KokunoYumeto/number-theory-and-combinatorics-workbench/tree/f8fb95cdf203290e975ee56a8b1870f62dd8ebff/code/freitas-stoll-genus-four-chabauty}.
\end{thebibliography}
\end{document}